\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.07in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Beyond Bipartite Cuts: The Geometry of Multipartite Entanglement Costs},pdfauthor={Jiankun Su}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\F}{\mathrm F}
\newcommand{\Om}{\Omega}
\newcommand{\id}{\mathbb I}
\newcommand{\bC}{\mathcal C}
\newcommand{\X}{\Psi}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon preprint #1 (2026)}}
\title{\bfseries Beyond Bipartite Cuts:\\[3pt]\Large The Geometry of Multipartite Entanglement Costs}
\author{Jiankun Su\\[2pt]\small Kunming, China}
\date{\small 21 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How much does it cost to prepare a multipartite pure state from Bell pairs priced by distance?
For uniform abelian code states, the Gaussian cut price of arithmetic tensor geometry is the optimal mean bill when a random projection determines the tariff and its order is known before purchase.
With no advance information the optimum is the ordinary distance-weighted cost.
For every positive integer $h$ we give $h+1$ binary linear code states that become locally unitarily equivalent whenever any two laboratories are joined.
On two unit equilateral triangles sharing a side, their exact preparation costs are all the integers from $8h$ to $9h$.
The same values hold per copy with vanishing global error and joint local operations across copies, even if separable channels are allowed.
On a family of planar kites the spacing between consecutive costs is the length of the shared base.
We prove a finite-error inequality by evaluating a single channel on the supplied network, on the network with one edge replaced by independent maximally mixed systems, and on the completely mixed input.
A partial transpose controls the two ends of the replaced edge simultaneously. On any parallelogram the two extreme members of our family require respectively two and four possible advance messages to attain their common spectral price. For the second state we also determine the optimal two- and three-message prices on every rhombus.
\end{abstract}

\section{The question}
If a network must be bought before the direction of a projected tariff is known, all directions must use a common supply. Giving just the ordering of the projected laboratories permits different supply paths for different orders. We ask how the value of this advance information depends on the entanglement being prepared.

Suppose that an experimenter can join any two of four laboratories and characterize the resulting three-party pure state up to local unitaries. How much does this information determine about the resources needed when the laboratories must remain separate?
Knowing the answer for all six choices includes the full Schmidt spectra for all bipartitions. It also gives every preparation cost for the grouped states. Our examples have identical answers to all six experiments and different costs before grouping.

The distinction between bipartite data and multipartite conversion already appears in the comparison of a triangle of EPR pairs with two GHZ states \cite{Bennett}.
Pairwise entanglement as a currency for preparation was studied in \cite{BR}, and graph-associated costs and exact tree constructions in \cite{YSM}.
Our grouping question uses more data than a list of cut entropies. A related structural issue is the local decomposition of stabilizer states \cite{BFG,EK}.
In particular, a three-party qubit stabilizer state has a normal form in Bell and GHZ factors.
Here we compute the grouped normal forms directly.

\paragraph{Model.}
Write $ij$ for an unordered edge of the four labeled sites.
Let $\Phi_D=D^{-1/2}\sum_{r=0}^{D-1}\ket{r,r}$.
A fixed input supplies $\Phi_{D_{ij}}$ on each edge.
Put $m_{ij}=\log D_{ij}$, $M=\sum_{ij}m_{ij}$ and $W=\sum_{ij}w_{ij}m_{ij}$, with base-two logarithms and positive prices $w_{ij}$.
For physical Bell-pair costs $m_{ij}$ are nonnegative integers and $w_{ij}$ are distances.
Local operations and classical communication (LOCC) are free. Ancillas are local, arbitrary joint processing at each site is allowed, and unused registers are traced out.
There is no other shared entanglement, catalyst, external relay, branch-dependent purchase, refund or postselection.
For a pure target $\xi$ the figure of merit is $F=\bra{\xi}\rho_{\rm out}\ket{\xi}$ on the entire target system.
Write $\bC_w(\xi)$ for the infimum of $\limsup_n W_n/n$ over Bell supplies and protocols with $F_n\to1$ for $\xi^{\otimes n}$.
All converses apply to trace-preserving separable channels (SEP), hence to LOCC and its closure at fixed input and output dimensions \cite{LOCC}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.86,every node/.style={font=\small}]
\foreach \x/\tag in {0/{Geometry},4.9/{$A$},9.8/{$B$}}{
 \begin{scope}[shift={(\x,0)}]
 \coordinate (a) at (0,1.58); \coordinate (b) at (0,-1.58);
 \coordinate (c) at (-.912,0); \coordinate (d) at (.912,0);
 \ifdim\x pt<1pt
  \draw[gray,densely dashed] (a)--node[pos=.34,fill=white,inner sep=1pt,text=black] {$\sqrt{3}$}(b);
  \draw[teal!85!black,thick] (a)--node[left] {1}(c)--(b)--(d)--(a) (c)--node[below,pos=.33] {1}(d);
 \else
  \draw[teal!85!black,very thick] (a)--node[left] {\ifdim\x pt<6pt 2\else 3\fi}(c)--node[left] {\ifdim\x pt<6pt 2\else 3\fi}(b)
   (c)--node[below] {\ifdim\x pt<6pt 2\else 3\fi}(d);
  \ifdim\x pt<6pt
    \draw[teal!85!black,very thick] (a)--node[right]{1}(d)--node[right]{1}(b);
  \fi
 \fi
 \foreach \pt/\num/\dir in {a/1/above,b/2/below,c/3/left,d/4/right}
   \fill (\pt) circle (2.7pt) node[\dir=1pt] {\num};
 \node at (0,-2.55) {\tag};
 \end{scope}}
\end{tikzpicture}
\caption{The six distances (left) and two optimal Bell supplies (middle and right).
All distances except $12$ are one. Edge labels on the two supplies count qubit Bell pairs for a single binary target. A missing edge carries zero pairs.}
\label{fig:supply}
\end{figure}

\paragraph{States.}
Let $q\ge2$ be a prime power and $\omega=\exp(2\pi i/q)$. The phase variables below are in $\mathbb Z/q\mathbb Z$.
Define
\begin{align*}
 Q_{ij|kl}&=q^{-1}\sum_{x,y=0}^{q-1}\omega^{xy}\ket{x,x,y,y}_{ijkl},
 &G_L&=L^{-1/2}\sum_{x=0}^{L-1}\ket{x,x,x,x},\\
 A&=Q_{12|34}\otimes Q_{13|24}\otimes Q_{14|23},
 & B&=G_q\otimes T .
\end{align*}
Here $T$ is any four-party pure state of local dimension $q^2$ whose two-site marginals are maximally mixed. This is the absolutely maximally entangled condition \cite{AME}. One choice, with $d=q^2$ and $\alpha\in\mathbb F_d\setminus\{0,1\}$, is
\begin{equation}\label{eq:ame}
 T=d^{-1}\sum_{x,y\in\mathbb F_d}\ket{x,y,x+y,x+\alpha y}.
\end{equation}
Indeed any two coordinates determine the two inputs, as do their complements.
The sums and products in \eqref{eq:ame} use field operations, whereas the phases in $Q$ use cyclic arithmetic.
For $q=2$ the field is $\mathbb F_4$.
Positive Fourier transforms on the last two slots of $Q$ give the uniform superposition of $(x,x,c,d')$ with $x+c+d'=0$. Thus \eqref{eq:ame} gives representatives of both states as uniform finite abelian subgroup states, binary linear when $q=2$.
All tensor products keep the four laboratories fixed.

\paragraph{Main results.}
Theorems~\ref{thm:main} and~\ref{thm:open} give the costs and converse. Sections~\ref{sec:price} and~\ref{sec:messages} study advance information. Table~\ref{tab:prices} summarizes the binary example.

\begin{thm}\label{thm:main}
Let $a,b$ be nonnegative integers, $h=a+b>0$, and $\X_{a,b}=A^{\otimes a}\otimes B^{\otimes b}$.
\begin{enumerate}
\item For fixed $q,h$, the $h+1$ states are locally unitarily equivalent for every partition into fewer than four parties. The unitaries may depend on the partition.
\item Suppose
\begin{equation}\label{eq:prices}
 \begin{gathered}
 w_{13}=w_{14}=u,\quad w_{23}=w_{24}=v,\quad w_{34}=s,\quad w_{12}=t,\\
 0<s\le\min(u,v),\qquad t\ge\max(u,v)+s/2 .
 \end{gathered}
\end{equation}
Then the LOCC and SEP asymptotic costs coincide and equal
\begin{equation}\label{eq:cost}
 \bC_w(\X_{a,b})=\big[3(u+v)h+s(2a+3b)\big]\log q.
\end{equation}
If $q$ is a power of two this is also the exact deterministic single-block cost in qubit Bell pairs weighted by distance.
\item Under the same price assumptions, for any single-block supply of arbitrary integer edge dimensions every SEP protocol satisfies
\begin{equation}\label{eq:fidelity}
 W\ \ge\ \big[3(u+v)h+s(2a+3b)\big]\log q
                  +(u+v+s)\log F .
\end{equation}
\end{enumerate}
\end{thm}

In Fig.~\ref{fig:supply}, $u=v=s=1$ and $t=\sqrt3$. For qubits one unit of cost is one Bell pair over unit distance.
The cost of a joint target is $8a+9b$. A deficit of $k$ in this budget forces $F\le2^{-k/3}$.
The result gives a separation in the actual optimal values, including for arbitrarily many copies.

\begin{proof}[Proof of part 1]
Keep laboratories $k,l$ separate and join the other two.
For $A$, one factor has $k,l$ on the same side of its displayed pairing. Its marginal on $kl$ is $q^{-1}\sum_x\ket{x,x}\bra{x,x}$.
Each remaining factor has marginal $\id/q^2$ on $kl$. For $B$ the GHZ factor gives the same classical correlation and $T$ contributes $\id/q^4$.
After local register permutations these are identical density matrices. Purifications therefore agree up to a unitary on the joint laboratory.
A common normal form is one three-party GHZ of dimension $q$ and two $\Phi_q$ pairs from the joint laboratory to each separate laboratory, up to pure local factors.
Taking products and then coarsening gives the claim. All single-site and two-site spectra are flat on their supports of dimensions $q^{3h}$ and $q^{5h}$ respectively.
\end{proof}

\section{A converse from replacing one edge}
We first derive the result that distinguishes the states. It allows a completely general pure state in addition to a shared coherent label.
For a unit vector $\psi$ on four sites denote its marginals by $\rho_S$ and put
\[
 d_i=\|\rho_i\|_\infty^{-1}\ (i=1,2),\qquad
 r_{1j}=\|\rho_{1j}\|_\infty^{-1}\ (j=3,4),\qquad
 \nu=\|\rho_{12}^{\mathsf T_2}\|_1,\qquad
 \eta=\frac{\nu}{d_1d_2r_{13}r_{14}} .
\]
Partial transpose is taken in fixed orthonormal bases. The trace norm in $\nu$ is the quantity underlying logarithmic negativity \cite{VW}.
These definitions refer only to $\psi$, excluding the additional label.

\begin{thm}\label{thm:open}
Let $N=\prod_{i<j}D_{ij}$, $E=D_{12}$, and let the target be $G_L\otimes\psi$.
Then for any trace-preserving separable preparation from the six independent maximally entangled pairs,
\begin{equation}\label{eq:open}
 F^6\le \frac{N^2 E}{L^6}\,\eta .
\end{equation}
\end{thm}

For a product remainder and an empty supply the best overlap is $1/L$, attained by a constant product output. Thus the power six cannot be reduced with the right hand side fixed.
For a single $\Phi_E$ on $12$ supplied and returned unchanged, $L=1$, $d_1=d_2=r_{13}=r_{14}=E$ and $\nu=E$.
Both the factor $E$ and the numerator $\nu$ are necessary in this example.

\subsection{The tensor estimate}
A local tensor $X_i$ has one physical output and three virtual indices of sizes $D_{ij}$.
Contract each edge by summing its equal indices, without conjugation and without normalization. Let $Z_0$ be the vector obtained by leaving the $12$ indices $a',b'$ open.
Write
\[
 \ket{\Om}=\sum_{\ell=1}^{E}\ket{\ell,\ell}_{a'b'},\qquad
 S=\bra{\Om}_{a'b'}\otimes\id,\quad Z=SZ_0,\quad
 w=\|Z\|,\quad \beta=\|Z_0\|,\quad R=\prod_i\|X_i\|_{\F}.
\]
Norms of vectors are Euclidean and $\|\cdot\|_{\F}$ denotes Frobenius norm.

\begin{lem}\label{lem:tensor}
For arbitrary complex local tensors and unit $\psi$,
\begin{equation}\label{eq:ten}
 |\langle\psi,Z\rangle|^{10}\le
                 \eta\, w^4\beta^2 R^4 .
\end{equation}
In particular, multiplying by $|\langle\psi,Z\rangle|^2\le w^2$ gives
\begin{equation}\label{eq:tensor}
 |\langle\psi,Z\rangle|^{12}\le
                 \eta\, w^6\beta^2 R^4 .
\end{equation}
\end{lem}
\begin{proof}
By homogeneity assume $\|X_i\|_{\F}=1$ for all $i$ and $w>0$. We first prove the bound up to a polynomial in logarithms of the virtual dimensions. We will remove it by taking powers of a fixed tensor contraction.

\paragraph{Decomposition at the two endpoints.}
For each edge $ij$ in $\{13,14,23,24\}$ flatten $X_i$ with the $ij$ index as row.
In its left singular basis, ordered by decreasing singular value, group positions $k,\ldots,\min(2k-1,D_{ij})$ for $k=1,2,4,\ldots$.
Project only at the endpoint $i$.
The projections at one site act on distinct legs and commute.
For a pair of choices $k_{13},k_{14}$ the corresponding tensor at site 1 has the following properties.
Its operator norm in each selected flattening is at most $k_{1j}^{-1/2}$, since the original squared singular values sum to one and the other projection is a contraction on the column space.
Its image in the output space together with $a'$, taking both selected legs as inputs, has dimension at most $U=k_{13}k_{14}$.
The same assertions hold at site 2 with $V=k_{23}k_{24}$.
Let
\[
 K=\prod_{ij\in\{13,14,23,24\}}(1+\lfloor\log D_{ij}\rfloor).
\]
There are at most $K$ pairs of pieces, counting the two sites together.

Order the images at site 1 by nondecreasing $U$, breaking ties arbitrarily, and take successive spans.
Let $J_i$ project onto the orthogonal increment at step $i$ and put $m_i=\tr J_i$ and $U_i=U$ for that step. Drop zero increments when summing over projectors.
Then $m_i\le U_i$, and each original piece lies in the sum of the increments up to its step.
Define $H_j,n_j,V_j$ at site 2 in the same way. These projectors act on the physical site \emph{and} its open index.

\paragraph{Truncation on physical systems.}
Fix $0<\epsilon\le1$. At site 1 discard the span of the eigenspaces of $\tr_{a'}J_i$ with eigenvalues greater than $K m_i/(\epsilon d_1)$ over all nonzero increments.
The retained projector $P_1$ has codimension at most $\epsilon d_1$ by the trace bound on each increment. Construct $P_2$ similarly and write $P=P_1\otimes P_2$ with identities understood. Then
\begin{equation}\label{eq:trunc}
 \|(\id-P)\psi\|\le\sqrt{2\epsilon},\qquad
 \|\tr_{a'}R_i\|_\infty\le\frac{K m_i}{\epsilon d_1},\qquad
 \|\tr_{b'}T_j\|_\infty\le\frac{K n_j}{\epsilon d_2},
\end{equation}
where $R_i=(P_1\otimes\id)J_i(P_1\otimes\id)$ and
$T_j=(P_2\otimes\id)H_j(P_2\otimes\id)$.
The first inequality uses $\rho_i\le\id/d_i$ on each discarded subspace.

\paragraph{Small products of image dimensions.}
For a real threshold $\tau>0$ set
$Q=\sum_{U_i V_j<\tau}J_i\otimes H_j$.
This is an orthogonal projection. Put $Y=S^\dagger P\psi$.
A partial transpose on the physical system 2 and the open index $b'$ gives
\begin{align}
 \|(J_i\otimes H_j)Y\|^2
 &=\tr\big[(\rho_{12}\otimes\ket{\Om}\bra{\Om})(R_i\otimes T_j)\big]\notag\\
 &=\tr\big[(\rho_{12}^{\mathsf T_2}\otimes{\rm Swap}_{a'b'})
                     (R_i\otimes T_j^{\mathsf T})\big]\notag\\
 &\le\tr\big[|\rho_{12}^{\mathsf T_2}|
              (\tr_{a'}R_i\otimes(\tr_{b'}T_j)^{\mathsf T})\big]
 \le\frac{\nu K^2m_i n_j}{\epsilon^2 d_1d_2} .\label{eq:swap}
\end{align}
Indeed $D\otimes{\rm Swap}\le |D|\otimes\id$ for Hermitian $D$, and the full transpose of $T_j$ is positive.
In particular, no assumption of positivity of $\rho_{12}^{\mathsf T_2}$ is needed.
Orthogonality followed by Cauchy--Schwarz now bounds the contribution of all these products against the \emph{full} open contraction.
\begin{equation}\label{eq:low}
 |\langle QY,Z_0\rangle|
       \le K^2\beta\epsilon^{-1}\sqrt{\nu\tau/(d_1d_2)} .
\end{equation}

\paragraph{Large products of image dimensions.}
Expand $Z_0$ in the original tensor pieces at 1 and 2.
For a pair with $UV<\tau$, the nested spans imply that $Q$ is the identity on that pair's contribution. Hence this pair contributes zero against $(\id-Q)Y$.
For any remaining pair, consider the split $1a'3\mid2b'4$.
As a matrix across this split, $Y$ has operator norm at most $r_{13}^{-1/2}$. The factor $\Om$ has identity coefficient matrix and both physical projections are local across the split.
Every term of $Q$ is also a product contraction across it. Thus $(\id-Q)Y$ has operator norm at most $(1+K^2)r_{13}^{-1/2}$ there.

Contract edge $13$ first, joining the selected piece at 1 to $X_3$.
The resulting tensor has Frobenius norm at most $k_{13}^{-1/2}$ by the operator norm bound on the selected leg and $\|X_3\|_{\F}=1$.
The analogous bound for $24$ is $k_{24}^{-1/2}$.
The remaining indices $14,23,34$ connect the two sides. Flattening them as columns gives a product $CD^{\mathsf T}$ whose trace norm is at most $\|C\|_{\F}\|D\|_{\F}$.
Consequently the overlap for this pair of pieces is at most
$(1+K^2)(r_{13}k_{13}k_{24})^{-1/2}$.
The other split gives $(1+K^2)(r_{14}k_{14}k_{23})^{-1/2}$.
Taking the geometric mean and using $UV\ge\tau$ proves
\begin{equation}\label{eq:high}
 |\langle(\id-Q)Y,Z_0\rangle|
 \le K(1+K^2)(r_{13}r_{14}\tau)^{-1/4}.
\end{equation}

\paragraph{Removing the losses.}
Combine \eqref{eq:trunc}, \eqref{eq:low} and \eqref{eq:high}.
Up to a factor polynomial in $K$, the overlap is bounded by
\[
 \sqrt\epsilon\, w+
 A_0\epsilon^{-1}\tau^{1/2}+H_0\tau^{-1/4},
 \quad A_0=\beta\sqrt{\nu/(d_1d_2)},\qquad H_0=(r_{13}r_{14})^{-1/4}.
\]
Use $\tau=(\epsilon H_0/A_0)^{4/3}$. The last two terms each become
$D_0\epsilon^{-1/3}$, with $D_0=(A_0H_0^2)^{1/3}=\beta^{1/3}\eta^{1/6}$.
For $D_0\le w$, take $\epsilon=(D_0/w)^{6/5}$, so each term equals $w^{2/5}D_0^{3/5}$. Otherwise use $|\langle\psi,Z\rangle|\le w\le w^{2/5}D_0^{3/5}$ directly.
Apply the resulting estimate to the $k$-fold tensor powers of the same four tensors and the same test state, grouping each leg with its copies.
All quantities $w,\beta,\eta$ and the overlap multiply, whereas $K$ grows at most polynomially in $k$.
Taking $k$th roots and letting $k$ grow proves $|\langle\psi,Z\rangle|\le w^{2/5}D_0^{3/5}$.
Taking tenth powers and restoring the four tensor norms proves \eqref{eq:ten}.
Scalar tensors attain the constant one. We establish sharpness of the exponent below.
\end{proof}

\subsection{One channel on three inputs}
\begin{proof}[Proof of Theorem~\ref{thm:open}]
Refine the channel into product Kraus operators $K_z=\bigotimes_i K_{iz}$.
Use $p_z$ for the branch probability on the Bell input, $h_z$ on the input obtained by replacing only the $12$ pair by $\id/E\otimes\id/E$, and $q_z$ on the fully mixed input.
Each collection sums to one by trace preservation.
Writing $C_z=\prod_i\|K_{iz}\|_{\F}$ gives $q_z=C_z^2/N^2$.
Omit zero operators and set $X_i=K_{iz}/\|K_{iz}\|_{\F}$ for this branch.

For each label $x$ of $G_L$, take the row block $X_i^x$ at each site.
Denote the resulting quantities in Lemma~\ref{lem:tensor} by $Z_x,w_x,\beta_x,R_x$. Only the diagonal label strings have been kept, so
\begin{equation}\label{eq:prob}
 \sum_x w_x^2\le\frac{p_z}{Nq_z},\quad
 \sum_x\beta_x^2\le\frac{E h_z}{Nq_z},\quad
 \sum_x R_x^{1/2}\le1 .
\end{equation}
Indeed the true diagonal block is $C_z Z_x/\sqrt N$. The replaced edge gives an incoherent sum over its two indices with weight $E^{-2}$, while the remaining Bell pairs contribute $E/N$ to the squared normalization.
The last inequality follows from H\"older and $\sum_x\|X_i^x\|_{\F}^2=1$.

Let $f_z$ be the unnormalized squared overlap of branch $z$.
We use \eqref{eq:tensor} so that the three reciprocal H\"older exponents sum to one without a loss depending on $L$. With exponents $4,12,3/2$,
\begin{align*}
 f_z^{1/2}
 &\le \sqrt{Nq_z/L}\,\eta^{1/12}
             \sum_x w_x^{1/2}\beta_x^{1/6} R_x^{1/3}\\
 &\le \sqrt{Nq_z/L}\,\eta^{1/12}
 \left(\frac{p_z}{Nq_z}\right)^{1/4}
 \left(\frac{E h_z}{Nq_z}\right)^{1/12}.
\end{align*}
Squaring and summing uses $\sum_z p_z^{1/2}h_z^{1/6}q_z^{1/3}\le1$, proving \eqref{eq:open}.
The two auxiliary inputs only test the normalization of the same channel. They require no physical intervention in a preparation.
\end{proof}

\paragraph{The case without an extra label.}
When $L=1$ we can use \eqref{eq:ten} directly.
Since $R_x=1$ for the sole block of the normalized maps, \eqref{eq:prob} gives
$f_z\le(N^2 E\eta)^{1/5}p_z^{2/5}h_z^{1/5}q_z^{2/5}$.
Summing yields $F^5\le N^2 E\eta$. In particular the coefficient
of $\log F$ in \eqref{eq:mainnew} can be reduced from $3$ to $5/2$ when $b=0$.

\paragraph{Sharpness without an extra label.}
Fix $0<f\le1$. Among all finite-dimensional instances with $L=1$
and $F\ge f$, allowing the target and supply to vary, we have
\[
 \inf_{F\ge f} N^2 E\eta=f^5
\]
for both LOCC and SEP. The lower bound was just proved. For the reverse
bound take integers $1\le E\le D$, supply only $\Phi_E$ on $12$,
and use the target
\[
 \ket{\psi}=\frac{1}{\sqrt D}\left(
 \sum_{i=0}^{E-1}\ket{i,i,0,0}
 +\sum_{i=E}^{D-1}\ket{i,i,i-E+1,0}\right).
\]
The first two sites embed their inputs into the first $E$ basis positions
of $\mathbb C^D$. Sites 3 and 4 each prepare $\ket{0}$, in dimensions $D-E+1$
and one, respectively. These local
isometries give $F=E/D$. We have $d_1=d_2=r_{13}=r_{14}=D$ since
each of the four marginals is uniform on $D$ orthogonal vectors.
Tracing out sites 3 and 4 preserves coherence only within the first
$E$ terms. The partial transpose on site 2 consists of a swap divided by
$D$, another $D-E$ diagonal entries $1/D$, and zeros. Thus
\[
 \nu=\frac{E^2+D-E}{D},\qquad
 N^2E\eta=F^5\left(1+\frac{D-E}{E^2}\right).
\]
Taking $E=\lceil fD\rceil$ and letting $D$ grow gives the claimed infimum.

For the same four isometries normalized in Frobenius norm, $R=\beta=1$,
$w=E^{-1/2}$ and $|\langle\psi,Z\rangle|=D^{-1/2}$. Hence for $w>0$
the corresponding tensor statement is also sharp. For $0<s\le1$ we obtain
\[
 \inf_{|\langle\psi,Z\rangle|/w\,\ge\,s}
 \frac{\eta\beta^2 R^4}{w^6}=s^{10}.
\]
Indeed \eqref{eq:ten} gives the lower bound, and the same examples
with $f=s^2$ approach it. Consequently, if either of the bounds
\[
 F^r\le C N^2 E\eta,\qquad
 (|\langle\psi,Z\rangle|/w)^p\le C\eta\beta^2R^4/w^6
\]
holds universally with a dimension-independent constant $C$, then
$r\ge5$ or $p\ge10$, respectively, by letting the corresponding threshold
tend to zero. Sharpness for a fixed target family is a separate question.

\section{Preparation and the matching lower bound}
\subsection{A bound for a partition}
We record a version of the branch argument for GHZ distillation in \cite[Sec.~8]{SE}. The extension to a uniform support will also be useful after grouping laboratories.
\begin{lem}\label{lem:part}
Group the sites into $k\ge2$ parties, and let $M_*$ be the total log dimension of the crossing Bell pairs.
Suppose that in product bases of these parties the target has equal absolute amplitudes on $J$ distinct strings, and that the induced distribution on each party $i$ is uniform on $l_i$ values.
Then
\[
 F^{k-1}\le 2^{M_*} J\Big/\prod_i l_i.
\]
\end{lem}
\begin{proof}
Internal pairs can be absorbed into the local maps. Write $N_*=2^{M_*}$.
In a product Kraus branch $z$ let $p_z$ be its probability, $q_z=N_*^{-2}\prod_i\|K_{iz}\|_\F^2$ its probability under the fully mixed input, and $b_y$ the absolute output amplitude on string $y$ in the support.
The Bell contraction obeys $b_y\le N_*^{-1/2}\prod_i\|\bra{y_i}K_{iz}\|$.
Indeed, contracting all common indices of any two tensors costs at most the product of their Frobenius norms. Merging repeatedly proves the assertion.
H\"older over strings and the uniform multiplicities $J/l_i$ give
\[
 (\textstyle\sum_y b_y^{2/k})^k
 \le N_*^{-1}\prod_i\sum_y\|\bra{y_i}K_{iz}\|^2
 \le N_*q_z J^k/\prod_i l_i .
\]
The squared overlap of this unnormalized branch is at most $(\sum_y b_y)^2/J$.
Use $(\sum_y b_y)^{2k-2}\le(\sum_y b_y^{2/k})^k(\sum_y b_y^2)^{k-2}$
and $\sum_y b_y^2\le p_z$. For $k=2$ omit the last factor.
H\"older over branches, with $\sum_z p_z=\sum_z q_z=1$, finishes the proof.
\end{proof}

\subsection{Pricing a fixed supply}
\begin{proof}[Proof of Theorem~\ref{thm:main}, parts 2 and 3]
Write $\lambda=\log q$, $D_i'=\sum_{j\ne i}m_{ij}$ and $m=\min(u,v)$.
Apply Theorem~\ref{thm:open} with $L=q^b$ and $\psi=A^{\otimes a}\otimes T^{\otimes b}$.
Every two-site marginal of this remainder is separable, so $\nu=1$.
We have $d_1=d_2=q^{3a+2b}$ and $r_{13}=r_{14}=q^{5a+4b}$. Thus
\begin{equation}\label{eq:mainnew}
 M+\tfrac12m_{12}\ \ge\ (8a+9b)\lambda+3\log F .
\end{equation}
Next, join $3,4$. The normal form in part 1 has $J=q^{5h}$ and local alphabet sizes $q^{3h},q^{3h},q^{5h}$ in support bases.
Lemma~\ref{lem:part} gives
\[
 M-m_{34}\ge 6h\lambda+2\log F.
\]
Also $D_i'\ge3h\lambda+\log F$ for $i=1,2$ by the Schmidt spectra.
In general, across a cut a product Kraus branch has Schmidt rank at most the input rank $R_*$, so its normalized squared overlap with a flat rank-$r$ target is at most $R_*/r$ by Cauchy--Schwarz in Schmidt bases. Averaging gives the same bound.

The identity
\begin{align*}
 W={}&s(M+\tfrac12m_{12})+(m-s)(M-m_{34})\\
    &+(u-m)D_1'+(v-m)D_2'+(t-\max(u,v)-s/2)m_{12}
\end{align*}
has nonnegative coefficients by \eqref{eq:prices}. It gives \eqref{eq:fidelity}, including the coefficient $u+v+s$ of $\log F$. This holds separately for each block and each purchase.

For the upper bound, order the edges as $12,13,14,23,24,34$.
Exact LOCC constructions in units of $\Phi_q$ use
\begin{equation}\label{eq:protocols}
 A:\ (0,2,1,2,1,2),\qquad B:\ (0,3,0,3,0,3).
\end{equation}
For $B$, prepare locally at 3 and teleport the other three systems.
For $A$, prepare $Q_{12|34}$ at 3 and teleport one $q$-dimensional register to each other site. Start the other two factors with Bell pairs on $13,24,14,23$ carrying labels $x,y,z,w'$ respectively.
Sites 3 and 4 can compute $x+w'$ and $y+z$ coherently. One remote phase between 3 and 4 suffices because
\[
 (x+w')(y+z)-xz-w'y=xy+zw'.
\]
The two subtracted phases are local at 1 and 2. All temporary sums are uncomputed.

For completeness, the required controlled phase $\omega^{uv}$ uses a single $\Phi_q$ (cf.~\cite{YGC}).
The first site subtracts $u$ from its half labeled $r$ and reports the measurement outcome $j=r-u$. The second subtracts $j$ from its half, giving $u$, applies the phase with its local $v$, and measures the transferred label with bras $q^{-1/2}\sum_u\omega^{-ku}\bra u$.
The first site applies $\omega^{ku}$.
Each pair of outcomes has branch operator $1/q$ times the desired gate, including for data entangled with a reference.

The costs of \eqref{eq:protocols} are $(3u+3v+2s)\lambda$ and $(3u+3v+3s)\lambda$.
To supply $r$ copies of $\Phi_q$ on an edge, $\lceil r\lambda\rceil$ qubit Bell pairs suffice by local preparation and teleportation in an embedded subspace.
Rounding once per edge is negligible per copy and unnecessary when $q$ is a power of two.
Apply \eqref{eq:fidelity} to $(na,nb)$ and divide by $n$ to obtain the asymptotic equality.
\end{proof}

\paragraph{Euclidean realizations.}
Place sites 3 and 4 a distance $s$ apart, and 1 and 2 on opposite rays of their perpendicular bisector at distances $u$ and $v$ from either base site respectively.
For $u,v\ge s$,
\[
 t=\sqrt{u^2-s^2/4}+\sqrt{v^2-s^2/4}
 \ge u+v-(2-\sqrt3)s > \max(u,v)+s/2.
\]
The first inequality follows since $z-\sqrt{z^2-s^2/4}$ decreases for $z\ge s$.
In particular, replacing one $A$ by one $B$ costs exactly $s\log q$ on every such kite.

\section{When the spectral price is operational}\label{sec:price}
We now consider an arbitrary finite set of $p\ge2$ distinct Euclidean points $x_i$ and the uniform state of a subgroup $C\le\prod_i A_i$ of finite abelian groups, with local basis indexed by $A_i$.
Affine translates and changes of local bases give the same costs.
Write $f(S)$ for the log Schmidt rank across $S\mid S^c$.
Let $K_S$ consist of codewords supported on $S$.
Each coset of $K_S+K_{S^c}$ gives an all-ones rectangular block of the coefficient matrix, with disjoint row and column sets for distinct cosets.
Thus all nonzero Schmidt coefficients agree and
\[
 f(S)=\log\frac{|C|}{|K_S||K_{S^c}|}.
\]
In particular $f$ is also the cut entropy in bits.

For a uniformly random unit vector $\theta$ in the linear span of point differences write $c=\mathbb E|\theta_1|$, using any orthonormal coordinates, and $y_i=\theta\cdot x_i/c$.
The Gaussian cut formula for ordinary spectral systems on the whole Euclidean flat \cite{ATG} gives the logarithmic price in bit-distance units
\begin{equation}\label{eq:gauss}
 H_x(C)=\mathbb E_\theta H_\theta,\qquad
 H_\theta=\sum_{j=1}^{p-1}(y_{\pi(j+1)}-y_{\pi(j)}) f(S_j).
\end{equation}
Here $\pi$ sorts the projected sites in increasing order and $S_j$ consists of its first $j$ sites.
The Gaussian expression uses $\sqrt{\pi/2}$ times the integral over thresholds. Separating radius and direction gives \eqref{eq:gauss} since a standard normal has mean absolute value $\sqrt{2/\pi}$.
A single Bell pair thus has price $\|x_i-x_j\|_2$.

\paragraph{An advance message.}
Draw $\theta$ once per block. Each Bell pair costs $|y_i-y_j|$.
Before buying, the laboratories receive one of $k$ possible public messages depending measurably on $\theta$.
The full direction is revealed after purchase. Denote the optimal asymptotic expected cost per copy by $C_k$, requiring only that the direction-averaged global overlap tend to one. The encoder sees the direction, not any future local measurement results.
The encoder, purchases and protocols may change with block length. Public randomness independent of $\theta$ may be fixed or conditioned upon.
Let $\mathcal O$ be the set of positive-probability orders modulo reversal. Projection ties have measure zero.

\begin{thm}\label{thm:timing}
For every such code,
\[
 C_1=\bC_x(C),\qquad C_k\ge H_x(C),\qquad
 C_{|\mathcal O|}=H_x(C).
\]
Here $\bC_x$ uses ordinary Euclidean edge distances.
The smallest alphabet attaining $H_x$ for \emph{all} codes is exactly $|\mathcal O|$, even allowing the encoder to depend on the code.
In particular $\bC_x=H_x$ for every code if and only if the points are collinear.
\end{thm}

\begin{proof}
For one fixed purchase the expected bill equals the Euclidean bill edge by edge. The protocol after purchase can always be replaced by one with fidelity arbitrarily close to or above the average, because neither input nor target depends on the direction. In the presence of shared randomness, discard choices of seed with conditional average error above the square root of the overall error. Among the remaining choices one has cost at most the mean divided by their probability, up to arbitrarily small slack. This proves the first identity.

For a given order, a supply with overlap $F$ must put at least $nf(S_j)+\log F$ qubit Bell pairs across prefix $S_j$ by the Schmidt argument.
Multiplying by successive gaps and summing bounds the bill below by
$nH_\theta+(y_{\max}-y_{\min})\log F$.
Apply this on $F\ge1/2$ only. The excluded probability vanishes and all directional widths and ideal prices are bounded.
Conversely the order up to reversal allows purchase on its path, with $\lceil nf(S_j)\rceil$ pairs on the corresponding edge.
A root prepares the state, compresses the remaining subtree isometrically on its Schmidt support, teleports it and repeats at the next site \cite{YSM}. This preserves all external coherence.
Rounding costs a bounded amount per block. This proves the price assertions.

For minimality we prove a more precise formula for the binary all-site GHZ state.
For a spanning tree $T$ let $\ell_\theta(T)=\sum_{ij\in T}|y_i-y_j|$.
Then
\begin{equation}\label{eq:treebook}
 C_k({\rm GHZ})=\min_{T_1,\ldots,T_k}
            \mathbb E_\theta\min_{j\le k}\ell_\theta(T_j).
\end{equation}
The right-hand side is a continuous-scenario instance of stochastic
$k$-adaptability under objective uncertainty \cite{BP,MMP}. The
candidate trees are fixed in advance, and a single projection determines
all edge prices. We show why this optimization suffices even for joint
quantum protocols with vanishing mean error.

The upper bound follows by announcing a cheapest tree and using one Bell pair per tree edge per copy.
For the converse fix any nonnegative edge prices $d$.
Let $l(r)$ count the components of the graph of edges of price at most $r$.
Across this partition the $n$-copy GHZ is a single shared label of dimension $2^n$. Lemma~\ref{lem:part} implies
\[
 \sum_{d_{ij}>r}m_{ij}\ \ge\ (l(r)-1)(n+\log F).
\]
When $l(r)=1$ the bound is immediate. Integrating in $r$ gives
$\sum d_{ij}m_{ij}\ge(n+\log F)\,{\rm MST}(d)$,
since Kruskal's algorithm leaves $l(r)-1$ edges above threshold, including in the presence of ties.
Condition on the message and on $F\ge1/2$. For each nonempty class the same purchase can achieve at least $1/2$ for some continuation.
Apply the last inequality to the conditional mean edge prices in that class, and take a minimizing tree for that class.
After summing, the expected bill restricted to good directions bounds from below the integral of the pointwise minimum of the resulting list times $n-1$.
Unused classes may be filled arbitrarily. The integral omitted on bad directions is uniformly negligible after division by $n$, since tree lengths are bounded. This works for changing encoders and, by conditioning, for randomized ones.

With distinct projected coordinates, the unique cheapest tree on the line is the sorted path. Each consecutive edge is uniquely cheapest across its prefix cut.
The optimum is the width. There are finitely many lists, so equality with the expected width requires a path for every positive-probability order modulo reversal.
Finally there is only one such order on a line. For noncollinear points two nonparallel pair differences admit open sets of directions with differing relative signs, yielding at least two orders.
\end{proof}

For instance, on an equilateral triangle of side one the tensor product of the three edge Bell pairs and two copies of a three-site GHZ state have identical flat Schmidt spectra on every cut \cite{Bennett}. Each has $H_x=3$. With a fixed purchase the edge pairs cost three by direct supply and the cut lower bound. Two GHZ states cost four by \eqref{eq:treebook} with $k=1$. The merger example below survives the stronger test of preserving all three-party descriptions.

The prices in this experiment are a specified resource rule. Neither the Euclidean metric nor the quantum formalism is inferred from the experiment.

\subsection{A sharp geometric example}
Define $\Gamma(x)=\sup_{C:H_x(C)>0}\bC_x(C)/H_x(C)$.
A regular polygon illustrates how large the loss of advance information can be.

\begin{prop}\label{prop:polygon}
For the vertices of a regular $p$-gon, $p\ge3$, one has $\Gamma(x)=2(p-1)/p$.
\end{prop}
\begin{proof}
For cyclically ordered vertices and $i\ne j$ let $I$ be the open arc of vertices from $i$ to $j$. Put
\[
 c_{ij}=\tfrac12\big(f(Ii)+f(Ij)-f(I)-f(Iij)\big),
\]
where juxtaposition denotes union. Purity gives the same value on either arc, and strong subadditivity gives $c_{ij}\ge0$.
The interval identity $f(S)=\sum_{i\in S,j\notin S} c_{ij}$ for any cyclic interval follows by telescoping the second differences first over $j$ in the complementary arc and then over $i$ in $S$. The boundary terms are $(f(S)+f(S^c)-f(\varnothing)-f(V))/2$ with $V$ the full set. This is the interval link representation \cite{links}.
Every half-plane cut of a convex polygon is an interval, so $H_x=\sum_{i<j}c_{ij}\|x_i-x_j\|$.
Likewise every edge cut of a boundary path is an interval, so its preparation bill per copy is at most the same sum with path lengths in place of chords.

Normalize the side length to one. Delete a uniformly random side. Two sites $k\le p/2$ steps apart have mean path distance $2k(p-k)/p$ and chord length $\sin(\pi k/p)/\sin(\pi/p)$.
The ratio is largest at $k=1$, since $\sin(\pi z)/(z(1-z))$ increases for $0<z<1/2$.
Indeed its derivative has numerator $\pi z(1-z)\cos(\pi z)-(1-2z)\sin(\pi z)$, zero at both endpoints with derivative $(2-\pi^2z(1-z))\sin(\pi z)$ changing sign once.
The cheapest path costs no more than the mean, proving the upper bound.
For GHZ the minimum spanning tree has length $p-1$.
The expected normalized width equals half the perimeter, since the total variation along a projected convex boundary is twice its width. This gives equality.
\end{proof}

\section{Information lost by grouping the laboratories}\label{sec:messages}
Return to $\X_{a,b}$ using the code representatives from \eqref{eq:ame}. Every Euclidean placement gives the same $H_x$ at fixed $h$ by the spectra in Theorem~\ref{thm:main}.
On a planar kite as above,
\begin{equation}\label{eq:kite}
 H_x(\X_{a,b})=h\lambda\big[u+v+2(t+s)\big],\qquad
 \bC_x-H_x=\lambda\big[2h(u+v-t)+bs\big],
 \quad \lambda=\log q .
\end{equation}
Indeed the expected normalized width is half the perimeter $u+v$.
Each singleton cut crosses one diagonal and each balanced line cut crosses both diagonals, since the diagonals intersect.
Thus the expected middle gap is $t+s-(u+v)$. The price follows from weighting the full width by $3h\lambda$ and the middle gap by an additional $2h\lambda$.
The first term of the difference is common to the family. The second distinguishes states with the same full set of grouped descriptions.

\begin{thm}\label{thm:alphabet}
Place $1,2$ and $3,4$ at opposite vertex pairs of any nondegenerate parallelogram.
The least number $k$ of advance messages for which $C_k(\X_{a,b})=H_x(\X_{a,b})$ is
\[
 \begin{cases} 2 & b=0,\\ 4 & b>0. \end{cases}
\]
The converse holds for SEP. This counts the number of possible messages per block, not the number of bits per prepared copy.
\end{thm}

\begin{proof}
Translate the center to the origin. Projected coordinates come in opposite pairs.
There are four orders modulo reversal. The two outer sites are either $1,2$ or $3,4$, and in either case the middle cut is $13\mid24$ or $14\mid23$.
All four orders have positive probability because the two half-diagonals are linearly independent.
The path construction attains the price with four messages.
When $b=0$, announce just the outer pair.
For outer sites $1,2$, the supply for $A$ in \eqref{eq:protocols} has both outer degrees three and both possible middle cut loads five, in $q$-ary units.
It therefore attains the directional price in either order.
For outer sites $3,4$ permute the protocol. The pairing factors of $A$ are permuted under site permutations, up to local register order.
Rounding across many copies costs $O(1)$ uniformly in the direction.

For necessity consider any purchase used on some direction with $F\ge1/2$ for $n$ copies. For a cut $S$ let $L(S)$ denote its crossing supply in bits and set
\[
 e(S)=L(S)-nf(S)+1\ge0 .
\]
These slacks depend only on the purchase.
For order $o$ let $R(o)$ be the sum of the two outer singleton slacks and the middle cut slack.
The three balanced cut loads sum to $2M$, so $2M\ge15nh\lambda-3$.
If $o,o'$ have different outer pairs, their four singleton slacks sum to $2M-12nh\lambda+4$. Thus
\begin{equation}\label{eq:other}
 R(o)+R(o')\ge3nh\lambda+1 .
\end{equation}
If they have the same outer sites, say 1 and 2, and opposite middle orders, then
\[
 L(1)+L(2)+L(13)+L(14)=2M+2m_{12}.
\]
By \eqref{eq:mainnew} the right hand side is at least $n(16h+2b)\lambda-6$.
The four corresponding ideal loads sum to $16nh\lambda$.
Since the repeated singleton slacks in $R(o)+R(o')$ are nonnegative,
\begin{equation}\label{eq:same}
 R(o)+R(o')\ge2nb\lambda-2 .
\end{equation}
The proof for outer sites 3 and 4 uses \eqref{eq:mainnew} with that edge designated, valid by the same marginal data.

For $b>0$ and large $n$, one purchase can therefore have $R(o)<nb\lambda/2$ for at most one order.
For $b=0$, a purchase can have $R(o)<nh\lambda$ for orders with at most one outer pair.
If there are too few messages, at least one order has $R(o)\ge n\delta$ for every good purchase, with $\delta=b\lambda/2$ or $h\lambda$ respectively.
Choose a common $\gamma>0$ such that each of the four orders has probability at least $\zeta>0$ with every normalized consecutive gap at least $\gamma$.
On that part of the uncovered order with $F\ge1/2$ the bill exceeds $nH_\theta$ by at least $n\delta\gamma$ minus the projected width.
On all other good directions the shortfall is at most the width.
Bad directions have vanishing probability. Thus the asymptotic excess is at least $\zeta\delta\gamma>0$, uniformly over changing partitions of the directions.
For independent public randomness the uncovered order may depend on the seed, but the lower bound on its measure is uniform before removing all bad events.
\end{proof}

\subsection{An intermediate bill that can be measured}
On any rhombus, let $t,s$ denote the diagonal lengths and let $P=\sqrt{t^2+s^2}$ be twice the side length.
Consider the \emph{specified} message revealing the outer pair. Call its price $C_{\rm outer}$.
This particular announcement need not attain $C_2$. Theorem~\ref{thm:menus} below optimizes over all binary announcements for $B$.
\begin{cor}\label{cor:outer}
On a nondegenerate rhombus,
\[
 H_x=h\lambda\big[P+2(t+s)\big],\qquad
 C_{\rm outer}=H_x+b\lambda(t+s-P).
\]
\end{cor}
\begin{proof}
Suppose the outer pair is $1,2$. Define $X,Y$ as the expectations of the absolute normalized projections of diagonals $12,34$ respectively, each multiplied by the indicator of this event.
In the first quadrant the event is $t\cos\phi>s\sin\phi$.
Since $c=2/\pi$, integration up to $\arctan(t/s)$ gives
\[
 X=t^2/P,\qquad Y=s(1-s/P),\qquad Y/X=s/(P+s)<1/2 .
\]
By reflection the four side prices integrated on this event all equal $X/2$. The resulting weights satisfy \eqref{eq:prices} with $(u,v,s,t)$ there replaced by $(X/2,X/2,Y,X)$.
The cost contributed by this event is therefore $\lambda(3Xh+Y(2a+3b))$.
Indeed one purchase must work on the event, and the expected bill integrates its prices edge by edge. As the event has fixed positive probability, vanishing average error allows a continuation with overlap tending to one on the conditional problem. Conversely the optimal fixed protocol works throughout the event.
Exchange $t,s$ for the other event. The two $X$ values sum to $P$ and the two $Y$ values sum to $t+s-P$.
The width and middle gap calculation gives the stated $H_x$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lcc}
\toprule
Information before purchase & $A$ & $B$\\
\midrule
None & $8$ & $9$\\
Outer pair specified & $4+2\sqrt3$ & $3+3\sqrt3$\\
Best two messages & $4+2\sqrt3$ & $11+3\sqrt3-\sqrt{13}-\sqrt{21}$\\
Best three messages & $4+2\sqrt3$ & $7+3\sqrt3-\sqrt{21}$\\
Order up to reversal & $4+2\sqrt3$ & $4+2\sqrt3$\\
\bottomrule
\end{tabular}
\caption{Exact asymptotic bills on the rhombus of Fig.~\ref{fig:supply}, $q=2$. For $B$, learning just the outer pair costs more than using the best binary announcement. Four messages attain the order price.}
\label{tab:prices}
\end{table}

\subsection{Optimal two- and three-message prices}\label{sec:menus}

For $B=G_q\otimes T$, teleport $T$ along a star and distribute $G_q$
along a possibly different path. A binary announcement can identify the
cheaper of two such purchases. The converse allows all measurable
announcements and arbitrary joint block protocols.

Label the diagonals so that $t\ge s>0$. With $P=\sqrt{t^2+s^2}$, define
\[
 F_j(t,s)=jP+2s-\sqrt{j^2t^2+(j+2)^2s^2}\quad(j>0),
 \qquad f_j=F_j(t,s),\quad g_j=F_j(s,t).
\]
Here $F_j$ denotes a geometric function.

\begin{thm}\label{thm:menus}
On any nondegenerate rhombus, with $\lambda=\log q$ and
$H=H_x(B)=\lambda[P+2(t+s)]$, the optimal prices are
\begin{align}
 C_2(B)&=H+\lambda\min\left\{\frac{f_3+g_3}{2},\,3(P-t)\right\},
       \label{eq:binary}\\
 C_3(B)&=H+\frac{\lambda}{2}g_3 .\label{eq:ternary}
\end{align}
Both hold for LOCC and SEP. The two candidates in \eqref{eq:binary}
exchange order exactly once for $t/s\ge1$, at $t/s=(15+\sqrt{481})/16\simeq2.308232$.
The binary price is strictly below $C_{\rm outer}(B)$.
\end{thm}

\begin{proof}
We first reduce an arbitrary purchase to four numbers.
Let $X=|y_1-y_2|$, $Y=|y_3-y_4|$ be the normalized projected
diagonal lengths, and set
\[
 U=(X-Y)_+,\quad V=(Y-X)_+,\quad Z=\min(X,Y).
\]
The two outer gaps are $(U+V)/2$ each. The middle gap $Z$ corresponds
to $13\mid24$ when $(y_1-y_2)(y_3-y_4)>0$ and to $14\mid23$ when
the product is negative. This sign is fair and independent of $(X,Y)$
by reflection. The ideal directional bill for one copy in units of
$\lambda$ is $3(U+V)+5Z$.

For exact preparation of $n$ copies, divide all supply counts by
$n\lambda$. Section~3 then bounds singleton, balanced and merged loads
below by $3,5,6$ respectively and gives $2M+m_{ij}\ge18$ on every edge.
We justify the same reduction for vanishing mean error below. For a normalized supply write $L(S)$ for its cut loads and define
\[
 \alpha=\tfrac12(L(1)+L(2))-3,\quad
 \beta=\tfrac12(L(3)+L(4))-3,\quad
 c=L(13)-5,\quad d=L(14)-5,\quad z=(c+d)/2.
\]
All four coordinates are nonnegative. The excess bill for the purchase is
\begin{equation}\label{eq:excess}
 \alpha U+\beta V+
 \begin{cases}cZ&\text{on the first sign},\\dZ&\text{on the second sign}.\end{cases}
\end{equation}
Direct counting gives $M=6+\alpha+\beta$, $m_{12}=2+z-\beta$ and
$m_{34}=2+z-\alpha$.
Nonnegativity of $m_{12},m_{34}$ gives the upper bounds below.
Applying $2M+m_{ij}\ge18$ and $M-m_{ij}\ge6$ to the two diagonals
gives the lower bounds. Together these read
\begin{equation}\label{eq:region}
 \alpha,\beta\le 2+z,\qquad
 2\alpha+\beta,\ \alpha+2\beta\ \ge\ \max(4-z,2+z).
\end{equation}
Only necessary conditions have been used.

\paragraph{A relaxation with nine relevant vertices.}
If $z>1$, scale $(c,d)$ down to sum two and cap each of
$\alpha,\beta$ at three. Both final lower bounds are three, so this operation
preserves \eqref{eq:region} and cannot increase any bill.
For $0\le z\le1$, the lower boundary of the feasible polygon in
$(\alpha,\beta)$ is the broken line joining
\[
 (1-z,2+z),\quad ((4-z)/3,(4-z)/3),\quad (2+z,1-z).
\]
Indeed the two sloping constraints meet at the middle point and end at
the upper coordinate bounds. Every point above this boundary dominates
a point on it coordinatewise. These three corners depend affinely on
$z$, as do $(2z,0)$ and $(0,2z)$, the endpoints for $(c,d)$.
At a fixed $z$ take the product of the convex weights for a boundary
segment and for the $(c,d)$ interval. Each paired corner interpolates
linearly between $z=0$ and $z=1$. Thus every excess dominates a convex
combination of the following nine rows, with weights independent of direction.
\begin{center}
\begin{tabular}{cll}
\toprule
Row & $(\alpha,\beta)$ & $(c,d)$\\
\midrule
$L_+,L_-$ & $(0,3)$ & $(0,2)$ or $(2,0)$\\
$R_+,R_-$ & $(3,0)$ & $(0,2)$ or $(2,0)$\\
$J_+,J_-$ & $(1,1)$ & $(0,2)$ or $(2,0)$\\
$D_{12},D_{21},D_{*}$ & $(1,2),(2,1),(4/3,4/3)$ & $(0,0)$\\
\bottomrule
\end{tabular}
\end{center}
The subscript $+$ or $-$ identifies the sign on which the middle
surcharge vanishes. The last three row names are local to this proof.
For a list of purchases the pointwise minimum is concave in the list.
Replacing each entry by its convex combination and expanding over independent
choices of rows bounds the expected bill below by the cheapest list of rows.
This step optimizes over arbitrary decision regions, including disconnected ones.

Here is a precise finite-error justification. For $n$ copies call an event
good if its conditional global overlap is at least $1/2$ after fixing the direction
and any prior random seed. For each message used on a good event, divide
its edge counts by $r_n=n\lambda-1/3$. The bounds from Section~3 apply
in the stated units since the four unscaled lower bounds are
$3n\lambda-1,5n\lambda-1,6n\lambda-2,18n\lambda-6$.
Each normalized purchase is fixed for that message and seed, even if the
continuation varies. For an unused or exclusively bad message insert any row.
On good events use the pointwise minimum of the bounded surrogate bills.
Its integral over bad events is uniformly $O(\Pr[\mathrm{bad}])$, which
vanishes with the mean error. The full integral for every seed admits the
same finite-list lower bound. Finally $r_n/n\to\lambda$.

\paragraph{Four attainable rows.}
In the edge order of \eqref{eq:protocols} the purchases
\begin{equation}\label{eq:two-supplies}
 (0,0,3,1,2,3),\qquad(3,1,0,2,3,0)
\end{equation}
give $L_-$ and $R_+$ respectively. The first uses a star at 4 with two
pairs on each incident edge for $T$, plus a GHZ path $1,4,3,2$.
The second uses a star at 2 and the path $3,1,2,4$.
Interchanging 3 and 4 gives the other two rows. These protocols distribute
the designated registers of any $T$ in the theorem. The list is known in
advance. Send the index of a cheapest purchase for the realized direction.
Each purchase works deterministically, with the same bounded rounding overhead
as in Section~3 when using qubit pairs.

\paragraph{Integrals.}
Write $u_0=\mathbb E U=P-s$ and $v_0=\mathbb E V=P-t$.
Indeed $\mathbb E\max(X,Y)=P$ by the width identity.
Integrating in one quadrant gives
\[
 \mathbb E\min(jU,2Z)=f_j,\qquad
 \mathbb E\min(jV,2Z)=g_j .
\]
For the first identity subtract from $ju_0$ the integral of
$(jt\cos\phi-(j+2)s\sin\phi)_+$ on $[0,\pi/2]$.
The integral is $\sqrt{j^2t^2+(j+2)^2s^2}-(j+2)s$.
The normalization $\pi/2$ cancels the quadrant density.

For later comparisons, put $w=j/(j+2)$, $r=P/s$. Rationalization yields
\begin{equation}\label{eq:ratio}
 \frac{f_j}{u_0}=\frac{4w}{D(w,r)},\quad
 D(w,r)=1+w(r-1)+\sqrt{1+w^2(r^2-1)} .
\end{equation}
Exchange $t,s$ for $g_j/v_0$. Since $D$ increases with $w$ and $r$,
\begin{equation}\label{eq:constants}
 g_3\le\tfrac65 v_0,\qquad
 f_1\ge\tfrac59 f_3,\qquad f_2\ge\tfrac56 f_3,\qquad
 g_1\ge\tfrac59 g_3,\qquad g_2\ge\tfrac56 g_3.
\end{equation}
Also $f_3\ge g_3$ when $t\ge s$, since the difference is
\[
 (t-s)\left(\frac{16(t+s)}
 {\sqrt{9P^2+16t^2}+\sqrt{9P^2+16s^2}}-2\right).
\]
The denominator is at most $8(t+s)$ by the triangle inequality.

\paragraph{Optimality with two messages.}
For two rows of type $L,R$, the pair $L_-,R_+$ has expected excess
$(f_3+g_3)/2$. The two $L$ rows together cost $3v_0$, and the two
$R$ rows cost $3u_0$. Taking one $L$ and one $R$ of the same sign
gives $\mathbb E Z$, strictly larger than $(f_3+g_3)/2$ because
$UV=0$ and $\min(3U,2Z)+\min(3V,2Z)\le2Z$ with strict inequality
near $X=Y$. This also proves strict improvement over the outer-pair message.
Repeated rows cannot improve a minimum.
If neither row is of type $L,R$, the excess is at least $u_0+v_0$,
which exceeds $(f_3+g_3)/2$ by \eqref{eq:ratio}.

It remains to compare one $L$ with one other type. The calculation for
one $R$ follows by exchanging the diagonals, so we allow either ordering
of $t,s$ in this paragraph. Set $v=v_0$, $f=f_3$, $g=g_3$.
Opposite signs for $L,J$ are at least as good as matching signs.
Indeed, for any two base costs $p,q$ and surcharge $h\ge0$,
$\min(p+h,q)+\min(p,q+h)\le 2\min(p,q)+h$.
From \eqref{eq:excess}, twice the expected excess for $L,J$ with opposite
signs, or $L,D$ respectively, is
\[
 2v+f_1+g_2,\qquad 2b'v+f_{a'}
 \quad\big((a',b')=(1,2),(2,1),(4/3,4/3)\big).
\]
For example, with opposite signs the two minima are
$V+\min(2V,2Z)$ and $V+\min(U,2Z)$.
We show that these expressions are at least $\min(f+g,6v)$.

For clarity put $x=f/v$, $y=g/v\le6/5$.
If $P\le2s$, then $x\le3$ since $t\le\sqrt3s<7s/4$ implies
$3t+2s\le\sqrt{9t^2+25s^2}$.
Here use $\rho=5/9$ in $f_1\ge\rho f$.
If $P\ge2s$, use $\rho=2/3$ instead. Indeed for $r\ge2$,
$D(3/5,r)\ge(6/5)D(1/3,r)$ by comparing the linear and square-root
parts separately, and \eqref{eq:ratio} applies.
Concavity in $j$ of the truncated expectation gives
$f_{4/3}\ge(5f_1+f_3)/6$.
Thus, after dividing by $v$, the four expressions are bounded below by
\[
 2+\rho x+5y/6,\qquad 4+\rho x,\qquad
 2+5x/6,\qquad 8/3+(5\rho+1)x/6 .
\]
For $\rho=5/9$ subtract $x+y$ and use $x\le3$, $y\le6/5$.
For $\rho=2/3$ each expression minus $\min(x+y,6)$ is smallest
at $x=6-y$ for fixed $y$. The four differences there are
\[
 y/6,\qquad 2-2y/3,\qquad 1-5y/6,\qquad 1-13y/18.
\]
All are nonnegative since $0<y\le6/5$. This finishes the binary converse.

\paragraph{Optimality with three messages.}
Replacing a duplicate by any unused row cannot increase the pointwise
minimum, so it suffices to consider three distinct rows.
The list $L_+,L_-,R_+$ has expected excess $g_3/2$.
With three distinct rows all of type $L,R$, the only other possible
value is $f_3/2\ge g_3/2$.
If one of the types $L,R$ is absent, all rows pay at least $U$ or all
pay at least $V$, enough by \eqref{eq:constants} and $u_0\ge v_0$.
In the remaining case one $L$, one $R$ and a third row costing at least
$U+V$ are present. On $U>0$, for half the signs the $L$ row pays $2Z$
and every other row pays at least $U$. The analogous statement holds
for $V>0$ and the $R$ row. The expected excess is at least
$(f_1+g_1)/2\ge g_3/2$ by \eqref{eq:constants}.
This proves \eqref{eq:ternary}.

\paragraph{The change of optimal purchases.}
Write $r=t/s\ge1$. The two candidate costs coincide precisely when
\[
 \sqrt{9r^2+25}+\sqrt{25r^2+9}=8r+2 .
\]
Squaring gives $\sqrt{(9r^2+25)(25r^2+9)}=15r^2+16r-15>0$.
Squaring once more and canceling $60r$ yields $8r^2-15r-8=0$.
Both squarings are reversible in this range. The first candidate is smaller
at $r=1$ and the second at $r=3$, proving the asserted switch.
\end{proof}

For the geometry in Fig.~\ref{fig:supply}, the transition lies above
$\sqrt3$. Thus $C_2(B)/\lambda=11+3\sqrt3-\sqrt{13}-\sqrt{21}$
and $C_3(B)/\lambda=7+3\sqrt3-\sqrt{21}$. The alphabet size is per
block, so a three-message alphabet is distinct from a fixed one-bit message.

\section{What distinguishes the states before a merger?}
There is an elementary way to see the obstruction to making the six grouped descriptions compatible.
For $A$, laboratory 1 uses three distinct registers for its classical correlations with laboratories 2, 3 and 4 in the displayed bases. For $B$ all three correlations use the same register.
Each merger separately permits a relabeling of registers, erasing this distinction. A single change of basis at each site must respect the three correlations simultaneously.

\begin{prop}\label{prop:common}
Fix the family $\X_{a,b}$. The largest number of perfectly agreeing, positive-probability outcomes of local measurements with finitely many outcomes, using only the state and no communication or extra shared randomness, is $q^b$.
\end{prop}
\begin{proof}
At site 1 denote the standard basis labels by $(g,x_2,x_3,x_4,z)$, where $g$ labels the $b$ GHZ registers, $x_j$ the $a$ registers shared classically with $j$, and $z$ the remaining registers.
The joint density matrix on $1,j$ is diagonal and uniform subject only to the two sites having the same $(g,x_j)$.
Conditional on this pair of labels, the two sides have independent maximally mixed residual systems, each of dimension $q^{2h}$.
A local measurement is described by positive effects summing to the identity.
If the measurement outcomes agree with probability one, their conditional distributions must therefore be point masses with the same value.
A positive effect with zero probability on a full-rank conditional state vanishes on that conditional support, by positivity and zero trace of the compression. The unique certain effect therefore acts as the identity there.
For every basis vector at site 1 the outcome is thus a function of $(g,x_j)$ for each $j$, even for nonprojective measurements.
All triples of the $x_j$ occur at fixed $g$. Consequently the outcome is a function of $g$ alone.
Measuring $g$ realizes the bound.
\end{proof}

In particular $b\log q$ is an intrinsic common classical label size in this family. On the kites of \eqref{eq:kite} its coefficient in the cost at fixed $h$ is exactly the base length. This statement does not posit a general resource monotone for measurements without communication.

\subsection{Exponential bounds in both directions}
\begin{prop}\label{prop:anti}
Use the specific $T$ in \eqref{eq:ame}. Fix $h$ and write $\xi_b=\X_{h-b,b}$.
For any SEP conversion from $\xi_b$ to $\xi_{b'}$ the target overlap satisfies
\[
 F\le
 \begin{cases}
 q^{-(b'-b)/3},& b'>b,\\
 q^{-(b-b')},& b'<b .
 \end{cases}
\]
For $n$ copies to $n$ copies the exponents are multiplied by $n$.
\end{prop}
\begin{proof}
For $b'>b$, synthesize the input with \eqref{eq:protocols} using exact $\Phi_q$ resources, then compose with the conversion. Equation~\eqref{eq:mainnew} for the target gives the first bound.

For the other direction $\xi_b$ has $J_b=q^{6h-b}$ product basis terms of equal modulus. Its maximal squared overlap with a unit product vector is exactly $J_b^{-1}$.
To see this, fix all $B$ labels. In the remaining $A$ factors each edge label occurs at precisely two sites.
Remove the phases by the triangle inequality and contract the resulting network, bounding the sum by the product of the four local slice norms as in Lemma~\ref{lem:part}.
Now sum these products over the $B$ strings. On each of $12$ and $34$ the pair of local $B$ labels uniquely specifies the full $B$ string by \eqref{eq:ame}.
Cauchy--Schwarz between the two sides bounds the sum by one, since on either side the sum of squared products of slice norms is at most the sum over all local label pairs, equal to one.
Restoring the normalization proves the upper bound and a single basis string attains it.
For a product Kraus decomposition of the conversion, Cauchy--Schwarz on the source expansion now yields
\[
 F\le\sum_z\sum_{y\in{\rm supp}(\xi_b)}
       |\langle\xi_{b'}|K_z|y\rangle|^2
   \le J_{b'}^{-1}\sum_{z,y}\|K_z\ket{y}\|^2
   =J_b/J_{b'}.
\]
These arguments group all copies at their respective sites.
\end{proof}

\section{Scope and related questions}
The Gaussian formula is an input from arithmetic tensor geometry \cite{ATG}. Algebraic restrictions can compare coherent sharing with pairwise resources without imposing the normalization of a physical channel. See also the discussion of wire capacity in \cite{Feng}.
Here the two timing rules give different operational prices under the same trace-preserving resource model.
The partition estimate builds on the GHZ strong converse of Shekhar and Elkouss \cite{SE}. Related network distillation bounds are studied in \cite{IRT}.
The ingredient used for the four-party costs is the simultaneous control of both endpoints of one replaced edge in \eqref{eq:swap}, combined with the two crossing flattenings.

Two recent preprints of Diao are close in theme.
One exhibits a sixteen-party separation with pricing functions matched after mergers \cite{Diao16}.
The other studies local factorization of four-party stabilizer states and an obstruction to approximate product filtering \cite{Diao4}.
The four-party perfect states of equal local dimension in \cite{Diao4}
also agree up to local unitaries after any merger. Indeed the two
unmerged sites have the same maximally mixed marginal, so the purifications
differ only by a unitary on the merged site. Our family combines agreement
after every merger with distinct, exactly determined preparation costs
at the same placement.
Proposition~\ref{prop:anti} controls unconditional output and gives no bound on fidelity conditioned on an arbitrarily rare success event.
We do not rely on the results of those preprints.

Theorem~\ref{thm:menus} shows that changing the aspect ratio can change the
best pair of purchases even though the minimal alphabet for attaining the cut
price stays fixed. For general pure code states it remains to determine which
state properties govern that alphabet. A second question concerns the cost
of joint targets $\X_{a,b}$ for two or three messages when both factors occur.
The formulas for $B$ alone do not establish additivity in this model.

The equal-price four-site network lies outside \eqref{eq:prices}.
For odd primes $q$ one may take $T$ to be two copies of the field
construction \eqref{eq:ame} with $d=q$.
Our results do not decide whether three copies of that $B$ can be prepared
deterministically from 26 maximally entangled pairs of dimension $q$.

\paragraph{Disclosure.}
AI tools assisted with the mathematical analysis, numerical
checks and preparation of the manuscript.

\end{document}